\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[left=27mm,right=27mm,top=25mm,bottom=25mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\dd}{\mathrm d}
\title{Sharp finite-observation discrimination of a DC signal\par
 against unknown damped oscillatory modes}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026 \quad (J300-A, Revision 1, release preparation)}
\hypersetup{pdftitle={Sharp finite-observation discrimination of a DC signal against unknown damped oscillatory modes},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
A constant signal is to be distinguished from zero in the presence of at most $L$ real damped oscillatory modes in each of two independently admissible worlds. Decay rates and positive frequencies range over fixed compact bands bounded away from zero; amplitudes are bounded and permit a neighborhood of zero. Put $d=4L$. For sufficiently short positive windows $T$ and small drift gaps $s$, every predetermined menu of at most $d$ scalar time tags admits an exact null--alternative alias, uniformly even for arbitrarily clustered tags. Conversely, $d+1$ equally spaced tags distinguish distinct constant components on every positive horizon. On short windows their worst-case absolute separation, and that of the entire continuous record, are both of order $sT^d$. The grid lower bound uses a discrete annihilating polynomial, including repeated roots; the matching separation upper bound uses a legal two-world Lagrange construction with fixed interior poles. The same fixed pair proves an independent Gaussian hard-budget converse for adaptive randomized policies, matched in order by repeated measurements on the fixed grid: for fixed error probability, the required trial count is $\Theta(1+\sigma^2/(s^2T^{8L}))$. Independent bounded constant calibration residuals give an exact all-time ambiguity threshold $s\le 2\varepsilon_{\rm DC}$; above it the effective separation is obtained by replacing $s$ with $s-2\varepsilon_{\rm DC}$. These statements concern an idealized scalar model, not any spacecraft measurement or apparatus.
\end{abstract}

\section{Introduction and scope}
A finite record of a scalar rate can contain a constant contribution and damped oscillations whose mean is nonzero on the observation window. A detection test must distinguish sets of possible records rather than fit a single specified collection of modes. When the null and alternative have independent nuisance parameters, their difference can have twice as many physical modes as either world alone. The resulting dimension, rather than the number of modes in one fit, controls the shortest reliable observation menu.

The motivating two-axis drift-rate model is $\dot{\mathbf{s}}(t)=\mathbf r+\mathbf p_0+\mathbf p_{\rm osc}(t)+\boldsymbol\eta(t)$, with an unknown constant drift $\mathbf r$, constant patch contribution $\mathbf p_0$, a finite sum of constant-amplitude or exponentially damped oscillations, and an independent observation-error term. Calibration constrains the projections $|\mathbf u_k^\top\mathbf p_0-y_k|\le\varepsilon_k$; the scalar observable below is one component, after subtraction of the calibrated constant. This idealized starting model, from the author's earlier internal T162 study, is specified completely here. For a specified positive frequency $\omega$, let $G$ be the Gram matrix of $(1,\cos\omega t,\sin\omega t)$ using the normalized inner product $T^{-1}\int_0^T fg\,\dd t$ and $G_{\rm osc}$ its two-by-two oscillatory block. If $v$ denotes the vector of overlaps of $1$ with these two oscillatory functions, the least-squares squared residual after projection is $1-v^\top G_{\rm osc}^{-1}v$, obtained by completing the square. The block determinant identity gives the Gram Schur complement
\begin{equation}
 \Delta=\det G/\det G_{\rm osc}.
\end{equation}
At an integer period the oscillatory means vanish and $\Delta=1$; at a half period their means are $0,2/\pi$, with oscillatory Gram block $I_2/2$, so $\Delta=1-8/\pi^2$. However, for a decaying mode $A e^{-\gamma t}\cos(\omega t+\varphi)$ its maximal absolute average over phase at an integer number of periods is
\begin{equation}
 \max_\varphi\left|\frac{A}{T}\int_0^T e^{-\gamma t}
 \cos(\omega t+\varphi)\,\dd t\right|
 =\frac{|A|(1-e^{-\gamma T})}{T\sqrt{\gamma^2+\omega^2}}.
 \label{eq:leak}
\end{equation}
Indeed the integral of the complex exponential is $(1-e^{-\gamma T})/(\gamma-i\omega)$ in that case. Neither the known-frequency projection nor this average establishes uniform two-world discrimination for independently unknown poles. We do not re-certify the historical numerical sample budgets.

The physical motivation is limited. Buchman and Turneaure \cite{Buchman} analyze patch-potential disturbances using rotor and housing spherical-harmonic expansions; their attribution has a qualification concerning polhode damping. The actual Gravity Probe B analysis \cite{Everitt} includes time-dependent misalignment and resonance terms, tracked evolving phases and polhode angles, and a separate measurement model (see their Eqs.~(1)--(2)). Here we freeze a hypothetical scalar constant-rate damping family. No theorem below describes the actual GP-B signal, calibration, estimator, noise, data, or apparatus, and no conclusion regarding its relativity results is drawn.

Classical exponential fitting uses Prony polynomials, Hankel matrices and Vandermonde systems to estimate frequencies and coefficients \cite{Potts}. We use the classical annihilation identity differently: to separate only the constant component without needing to identify any oscillatory poles. The main issues are exact aliasing for nonuniform clustered tags, collision-uniform quantitative separation, and a fixed admissible pair giving a noise converse. We make no general literature-priority claim.

\section{Frozen model and main deterministic result}
Fix an integer $L\ge1$, bands $[g_-,g_+]$, $[w_-,w_+]$ with strictly positive lower endpoints and nonempty interiors. All time and rate units are fixed. Our scalar observable on $[0,T]$ is
\begin{equation}
 Y(t)=r+\sum_{\ell=1}^{\ell_*}e^{-\gamma_\ell t}
 [A_\ell\cos(\omega_\ell t)+B_\ell\sin(\omega_\ell t)],
 \qquad 0\le\ell_*\le L .
 \label{eq:model}
\end{equation}
Each $\gamma_\ell\in[g_-,g_+]$, $\omega_\ell\in[w_-,w_+]$.
The amplitude prior is bounded and contains, for all $L$ slots, a fixed cube $|A_\ell|,|B_\ell|\le a$ for some $a>0$ (chosen inside any strict amplitude cap). A Euclidean per-mode cap or total-amplitude cap is accommodated by choosing a smaller fixed $a$. There is no positive lower amplitude bound. Collisions and zero or unused modes are permitted; padding by zero modes is harmless. The admissible drift belongs to a fixed interval containing zero and a one-sided interval of length $r_*>0$ from zero. For notation use $[0,r_*]$ as an admissible subinterval; if only the negative side is available, reverse all signs. Closed bounded priors give compact parameter images; the separation proofs themselves only use the indicated bounds and slack.

The hypotheses $\mathcal H_0,\mathcal H_1(s)$ have $r=0$ and $|r|\ge s$, respectively, with all nuisance parameters chosen independently within the same priors. Initially DC calibration is exact. For any finite tag set $X\subset[0,T]$, define
\begin{equation}
 D_X(T,s)=\inf_{Y_0\in\mathcal H_0,\,Y_1\in\mathcal H_1(s)}
 \max_{t\in X}|Y_1(t)-Y_0(t)|,
 \quad
 D_\infty(T,s)=\inf_{Y_0,Y_1}\norm{Y_1-Y_0}_{C[0,T]} .
 \label{eq:dist}
\end{equation}
For the empty menu set the maximum to zero. Tags are scalar point samples, predetermined without observations; repeated exact tags add no information. The infimum defining $D_\infty$ uses the same hypotheses. Distinguishability means a decision correct for every admissible world, not recovery of the full parameter vector.

\begin{theorem}[Sharp short-window deterministic threshold]\label{thm:main}
Let $d=4L$. There exist fixed positive $T_0,s_0,c,C$ depending only on the priors such that, simultaneously for $0<T\le T_0$ and $0<s\le s_0$:
\begin{enumerate}
\item Every predetermined menu with at most $d$ distinct tags has an exact alias between $r=0$ and a legal alternative $|r|=s$. The result is uniform in tag clustering.
\item The grid $G=\{kh:0\le k\le d\}$, $h=T/d$, satisfies
\begin{equation}
 c sT^d\le D_G(T,s)\le D_\infty(T,s)\le C sT^d.
 \label{eq:bracket}
\end{equation}
\item The last upper bound is witnessed by one legal pair with drift gap $s$, fixed poles and amplitudes proportional to $s$, independent of $T$, the tag menu and any sampling policy.
\end{enumerate}
In particular the minimal number of predetermined exact tags in this range is $4L+1$. On \emph{every} positive horizon the same equally spaced grid identifies the constant component from exact data, even outside the short-window range.
\end{theorem}

The grid lower bound is a statement about all cross-world pairs, including arbitrarily close or coincident poles. The exact lower-cardinality result, by contrast, constructs a pair for each prescribed menu. Neither statement presupposes that the nuisance parameters are furnished to the classifier. The last assertion of Theorem~\ref{thm:main} is an all-horizon sufficiency result, not an all-horizon necessity result.

\section{Collision-uniform grid certificate}
Any difference of legal records can be written
\begin{equation}
 F(t)=\Delta r+\sum_{j=1}^{m} b_j e^{\lambda_jt},\qquad
 0\le m\le d,\qquad \lambda_j=-\gamma_j\pm i\omega_j.
 \label{eq:diff}
\end{equation}
There are at most $2L$ physical modes across two worlds and two conjugate poles per mode. Equal continuous poles may be merged, zero coefficients omitted; keep conjugate symmetry. Define $z_j=e^{\lambda_jh}$ and
\begin{equation}
 P(z)=\prod_{j=1}^{m}(z-z_j)=\sum_{k=0}^m p_k z^k ,
 \qquad P=1\quad(m=0).
\end{equation}
Although distinct continuous poles may have identical discrete images, \emph{include} their roots with multiplicity. This polynomial is real and monic. Then
\begin{equation}
 \sum_{k=0}^m p_k F(kh)=\Delta r\,P(1).
 \label{eq:ann}
\end{equation}
This follows term by term from $P(z_j)=0$. No Vandermonde inversion using the unknown poles is required. Repeated roots do not invalidate the identity, and $|z_j|\le e^{-g_-h}<1$ for any $h>0$. Thus $P(1)\ne0$ and equal grid values imply $\Delta r=0$ on any positive horizon. In addition,
\begin{equation}
 \sum_{k=0}^m|p_k|\le\prod_{j=1}^m(1+|z_j|)\le 2^m,qquad
 |P(1)|\ge(1-e^{-g_-h})^m .
\end{equation}
Together these give the all-horizon pairwise inequality
\begin{equation}
 \max_{G}|F|\ge |\Delta r|\left(\frac{1-e^{-g_-h}}2\right)^m
 \ge |\Delta r|\left(\frac{1-e^{-g_-h}}2\right)^d .
 \label{eq:allT}
\end{equation}
If $g_-h\le1$, then $1-e^{-g_-h}\ge g_-h/2$. Hence
\begin{equation}
 \max_G|F|\ge |\Delta r|(g_-h/4)^d\ge c sT^d,
 \qquad c=\left(\frac{g_-}{4d}\right)^d .
 \label{eq:c}
\end{equation}
The case $m=0$ is included by the empty product. The lower estimate does not deteriorate with minimum pole spacing. It is a uniform pairwise certificate; a test may compare distances to the two feasible sets without knowing $P$.

\section{Exact aliases on arbitrarily clustered tags}
For both lower-bound constructions choose fixed interior poles with common decay rate and distinct positive frequencies:
\begin{equation}
 \gamma_*=(g_-+g_+)/2,\qquad
 \omega_j=w_-+\frac{j(w_+-w_-)}{2L+1},\quad 1\le j\le 2L.
 \label{eq:poles}
\end{equation}
Set $f_{2j-1}=e^{-\gamma_*t}\cos(\omega_jt)$ and
$f_{2j}=e^{-\gamma_*t}\sin(\omega_jt)$. Let $V$ be the $d\times d$ real jet matrix with $V_{ki}=f_i^{(k)}(0)$ for $0\le k<d$ and $1\le i\le d$. Its two columns for $j$ are the real and imaginary parts of $(-\gamma_*+i\omega_j)^k$. Enumerate the $d$ distinct conjugate poles as $\lambda_a$. The complex Vandermonde $W_{ka}=\lambda_a^k$ transforms to $V$ by the invertible pairwise column operations $(W_++W_-)/2$ and $(W_+-W_-)/(2i)$. Consequently
\begin{equation}
 |\det V|=2^{-2L}\prod_{a<b}|\lambda_b-\lambda_a|>0.
\end{equation}
Write $M=\norm{V^{-1}}_\infty$ (matrix maximum absolute row sum),
$R=\max(1,\sqrt{g_+^2+w_+^2})$. For $k\ge0,\ t\ge0$ we have $|f_i^{(k)}(t)|\le R^k$, by complex differentiation and the damping envelope. One explicit admissible range and constants for the theorem are
\begin{equation}\begin{aligned}
 T_0&=\min\left(1,\frac d{g_-},\frac{1}{2MdR^d}\right),
 &s_0&=\min\left(r_*,\frac{a}{2M}\right),\\
 c&=(g_-/(4d))^d, & C&=\frac{dMR^d}{d!}.
 \end{aligned}\label{eq:constants}\end{equation}
The numeral $1$ in $T_0$ is in fixed time units. Halve $s_0$ if strict prior endpoint slack is desired.

\begin{lemma}[Uniform confluent interpolation]\label{lem:cluster}
For every list of $d$ distinct ordered tags $0\le x_0<\dots<x_{d-1}\le T\le T_0$ and every real $s$, there is a real vector $u$ with $\norm{u}_\infty\le2M|s|$ satisfying
\begin{equation}
 s+\sum_{i=1}^d u_i f_i(x_k)=0,\qquad 0\le k<d .
 \label{eq:interpolate}
\end{equation}
\end{lemma}
\begin{proof}
The raw evaluation matrix may be ill-conditioned when tags coalesce. Instead transform its rows to factorial-normalized Newton divided differences
\begin{equation}
 B_{ki}=k![x_0,\ldots,x_k]f_i,\quad
 e_0=(1,0,\ldots,0)^\top .
\end{equation}
For distinct tags the row transformation is lower triangular, with diagonal entries
\[\frac{k!}{\prod_{j<k}(x_k-x_j)}.\]
They are nonzero (the empty product is one). The constant column maps to $e_0$.

The real divided-difference mean-value theorem gives $k![x_0,\ldots,x_k]f_i=f_i^{(k)}(\xi)$ for some $\xi\in[x_0,x_k]$: subtract the degree-$k$ interpolant and apply Rolle's theorem $k$ times to its $k+1$ distinct zeros. The case $k=0$ is evaluation. Equivalently the normalized divided difference is an average over the simplex of convex combinations of these nodes. Thus for every entry,
\begin{equation}
 |B_{ki}-V_{ki}|\le T\sup_{[0,T]}|f_i^{(k+1)}|
 \le TR^d,\qquad \norm{B-V}_\infty\le dTR^d.
\end{equation}
No inverse tag spacing appears. By \eqref{eq:constants},
$\norm{V^{-1}(B-V)}_\infty\le1/2$; the Neumann series for $I+V^{-1}(B-V)$ gives
$\norm{B^{-1}}_\infty\le2M$. Take $u=-sB^{-1}e_0$. Invertibility of the row transform proves the exact original equations and the coefficient bound.
\end{proof}

If a menu has fewer than $d$ distinct tags, pad it to $d$ by adding arbitrary distinct times within $[0,T]$, possible for $T>0$, including the empty menu. Apply Lemma~\ref{lem:cluster}. Split the $2L$ real mode pairs as
\begin{equation}\begin{aligned}
 Y_1(t)&=s+\sum_{j=1}^L [u_{2j-1}f_{2j-1}(t)+u_{2j}f_{2j}(t)],\\
 Y_0(t)&=-\sum_{j=L+1}^{2L}[u_{2j-1}f_{2j-1}(t)+u_{2j}f_{2j}(t)] .
 \end{aligned}\label{eq:split}\end{equation}
Their difference is exactly the left-hand expression in \eqref{eq:interpolate}. Each world has only $L$ modes at admissible interior poles, and $2Ms\le a$. Therefore the pair is legal and agrees on every original tag. If only negative drift is admissible, multiply both worlds by $-1$. This argument proves the lower cardinality uniformly, including tags at arbitrarily small relative separation. It does not claim a noiseless adaptive cardinality lower bound.

\section{A fixed Lagrange hard pair for the entire window}
\label{sec:pair}
For the same continuous poles introduce the Lagrange cardinal polynomials
\begin{equation}
 \ell_a(z)=\prod_{b\ne a}\frac{z-\lambda_b}{\lambda_a-\lambda_b},
 \qquad c_a=-\ell_a(0).
 \label{eq:lagrange}
\end{equation}
For every polynomial of degree less than $d$, interpolation evaluates it at zero. In particular,
\begin{equation}
 \sum_{a=1}^d c_a\lambda_a^k=-\mathbf 1_{\{k=0\}},
 \qquad 0\le k<d.
 \label{eq:moments}
\end{equation}
Conjugation permutes the nodes and weights, so
\begin{equation}
 H(t)=1+\sum_{a=1}^d c_a e^{\lambda_at}
     =1+\sum_{i=1}^d v_i f_i(t)
\end{equation}
is real. For the positive-frequency weight $c_+$ in a conjugate pair, the corresponding real coefficients are $v_{2j-1}=2\Re c_+$, $v_{2j}=-2\Im c_+$. Equation~\eqref{eq:moments} gives $Vv=-e_0$, so $v=-V^{-1}e_0$ and $\norm{v}_\infty\le M$.

The first $d$ derivatives (including order zero) of $H$ vanish at the origin. Let $Q(z)=\prod_{a=1}^d(z-\lambda_a)$. Then $Q(\dd/\dd t)H=Q(0)$, so
\begin{equation}
 H^{(d)}(0)=Q(0)=\prod_{j=1}^{2L}(\gamma_*^2+\omega_j^2)>0 .
 \label{eq:leading}
\end{equation}
Equivalently the interpolant of $z^d$ is $z^d-Q(z)$; evaluation at zero yields the same sign and value. This is genuine $d$th-order vanishing, not identically zero.

Set $F_s=sH$ and use \eqref{eq:split} with $u=sv$. The true drift gap is $s$, and amplitude slack follows from $sM\le a/2$. The derivative bound $\sup_{t\ge0}|H^{(d)}(t)|\le dMR^d$ and Taylor's theorem give
\begin{equation}
 |F_s(t)|\le\frac{s dMR^d}{d!}\,t^d,
 \qquad \norm{F_s}_{C[0,T]}\le CsT^d.
 \label{eq:fixed}
\end{equation}
The pair is determined by the fixed bands and $s$, independent of $T$, tags, observations or policy. Using $D_G\le D_\infty$ and \eqref{eq:c}, \eqref{eq:fixed} completes Theorem~\ref{thm:main}. For every other menu its separation is at most $D_\infty$. The result is a joint order bound in $s,T$, not an optimized asymptotic constant. In particular, increasing the number of predetermined tags cannot remove the intrinsic short-window scale.

\section{Deterministic bounded errors}
\begin{corollary}[Exact noise-box criterion]\label{cor:det}
With unknown additive errors bounded by $\varepsilon$ in absolute value at each tag, and closed bounded parameter priors, uniform exact classification from $X$ is possible if and only if $D_X(T,s)>2\varepsilon$. On the short-window range, $\varepsilon<c sT^d/2$ suffices on the grid, whereas $\varepsilon\ge C sT^d/2$ is ambiguous even for the entire record under a uniform error bound.
\end{corollary}
\begin{proof}
Pad to $L$ slots with zero coefficients and use compactness and continuity of the parameter-to-record map to attain the infimum. The two feasible images expanded by their max-norm error balls are disjoint precisely when their distance exceeds $2\varepsilon$. If the distance is at most $2\varepsilon$, a minimizing pair has a common midpoint record with both errors within the bound. For disjoint images a classifier may choose the class of the closer unexpanded feasible set, using the max norm. Equation~\eqref{eq:c} gives the grid sufficiency, while the fixed pair \eqref{eq:fixed} gives the full-record midpoint. For an open prior the strict conditions $D_X>2\varepsilon$ and $D_X<2\varepsilon$ still give sufficiency and impossibility, respectively; equality requires attainment.
\end{proof}
The same midpoint argument applies in continuous time to continuous errors of that uniform size, because the constructed midpoint difference is continuous.

\section{Independent Gaussian sampling with a hard trial budget}
Now assume each scalar trial reads $Y(t)+\xi$, with $\xi\sim N(0,\sigma^2)$ independently across trials, known $\sigma>0$ and repeat measurements allowed at any tag. A possibly randomized procedure chooses times in $[0,T]$ using prior observations and independent internal randomization, stops by a deterministic cap $N$, and decides between the hypotheses. Both worst-case error probabilities must be at most $\delta\in(0,1/2)$. Let $N_*(T,s,\sigma,\delta)$ denote the minimum such hard cap.

\begin{theorem}[Adaptive Gaussian minimax order]\label{thm:gauss}
On the simultaneous range in Theorem~\ref{thm:main}, with $d=4L$,
\begin{equation}\begin{aligned}
 N_*&\ge \max\left\{1,
 \frac{2\sigma^2(1-2\delta)\log((1-\delta)/\delta)}
 {C^2s^2T^{2d}}\right\},\\
 N_*&\le(d+1)\max\left\{1,\left\lceil
 \frac{18\sigma^2\log(2(d+1)/\delta)}{c^2s^2T^{2d}}
 \right\rceil\right\}.
 \end{aligned}\label{eq:gauss}\end{equation}
The lower holds for adaptive randomized policies and the upper uses predetermined grid repeats. For fixed $\delta$,
\begin{equation}
 N_*=\Theta\left(1+\frac{\sigma^2}{s^2T^{8L}}\right).
\end{equation}
Uniformly for $0<\delta\le1/4$,
\begin{equation}
 N_*=\Theta\left(\max\left\{1,
 \frac{\sigma^2\log(1/\delta)}{s^2T^{8L}}\right\}\right).
\end{equation}
The hidden constants depend only on the fixed priors (and on $\delta$ for the fixed-error form).
\end{theorem}
\begin{proof}
Use the policy-independent pair from Sec.~\ref{sec:pair}; denote its joint transcript laws by $P_0,P_1$. Include the common random seed and times, and pad stopped runs to $N$ with dummy observations of an identical fixed law in both worlds. Conditional on the same history, sampling kernels agree, so their contribution to KL is zero. Each genuine scalar observation contributes
\begin{equation}
 \KL(N(Y_0(t),\sigma^2)\|N(Y_1(t),\sigma^2))
 =\frac{F_s(t)^2}{2\sigma^2}\le\frac{C^2s^2T^{2d}}{2\sigma^2}.
\end{equation}
Including stopping and decision kernels, the chain rule gives $\KL(P_0\|P_1)\le NC^2s^2T^{2d}/(2\sigma^2)$. Binary data processing then yields
\begin{equation}
 \KL(P_0\|P_1)\ge (1-2\delta)\log\frac{1-\delta}{\delta}.
\end{equation}
Indeed the probabilities of deciding alternative are at most $\delta$ under the null and at least $1-\delta$ under the alternative; the binary divergence is minimized at these boundary values (monotonicity follows by differentiation). Zero trials cannot make both errors less than $1/2$. This proves the hard-budget lower bound, also for any nonadaptive policy.

For the upper, average $n$ repeats at each of the $d+1$ grid points. Their mean errors are independent $N(0,\sigma^2/n)$. Set $a_T=c sT^d/3$. The Gaussian tail and union bound give
\begin{equation}
 \Pr\left(\max_{k\le d}|\overline\xi_k|\ge a_T\right)
 \le 2(d+1)e^{-na_T^2/(2\sigma^2)}.
\end{equation}
With $n$ the maximum in the right-hand side of \eqref{eq:gauss}, this is at most $\delta$. Off the tail event the true class is within $a_T$ and the wrong class at distance at least $c sT^d-a_T=2a_T$. Classification by nearest feasible class is correct. The bound holds even if the infimum distances to nonclosed sets are used. Finally, for $\delta\le1/4$ the binary lower factor is comparable to $\log(1/\delta)$, as is the upper logarithm for fixed $d$. This proves both orders.
\end{proof}
There is no uniform matching-constant assertion as $\delta\uparrow1/2$. The theorem is about independent scalar Gaussian trials, not continuous-time noise, correlated measurements, signal-dependent noise, or time averages over exposures. The lower bound is not based on the menu-specific alias from Sec.~4; that would not justify an adaptive converse. No computational efficiency of the feasible-set rule is claimed.

\section{Independent constant DC calibration offsets}
\label{sec:cal}
A residual DC systematic is fundamentally different from the exponentially decaying nuisance. In the two-axis model specified in Section 1, the directions are $u_1=(1,0)^\top$, $u_2=(\cos\theta,\sin\theta)^\top$, $0<\theta\le\pi/2$. If the two projection errors are $e_1,e_2$ satisfying independent interval constraints $|e_i|\le\varepsilon_i$, then, after subtracting the nominal calibrated DC vector, its EW component has error
\begin{equation}
 b=\frac{e_2-\cos\theta\,e_1}{\sin\theta},\qquad
 \varepsilon_{\rm DC}=\cot\theta\,\varepsilon_1+
 \csc\theta\,\varepsilon_2 .
 \label{eq:projection}
\end{equation}
The error interval is exactly $[-\varepsilon_{\rm DC},\varepsilon_{\rm DC}]$: opposite corners attain its endpoints and convexity fills the interval. With no EW-sensitive DC constraint, the change $r\mapsto r+\eta$, $b\mapsto b-\eta$ preserves the observed sum whenever both worlds are legal, including in the history's two-component model when only the NS projection is calibrated.

\begin{theorem}[Independent bounded residuals]\label{thm:cal}
Replace the constant term in \eqref{eq:model} by $r+b$, with $b\in[-E,E]$, $E=\varepsilon_{\rm DC}\ge0$, independently selectable under each hypothesis. Keep the true drift hypotheses unchanged and put $q=(s-2E)_+$.
\begin{enumerate}
\item If $s\le2E$ (and $s$ is an admissible drift magnitude), there is an exact all-time alias, including equality at the threshold. No number of exact or independent Gaussian observations can distinguish the hypotheses uniformly with both errors less than $1/2$.
\item If $s>2E$, $0<s\le s_0$ and $0<T\le T_0$, the short-window deterministic theorem holds for the extended hypotheses with separation bounds $c qT^d\le D_G\le D_\infty\le C qT^d$, exact menu lower at $d$ tags, and the fixed full-window pair. The true drift gap in the hard witnesses is still $s$. Grid exact sufficiency holds for every $T>0$ whenever $s>2E$.
\item The deterministic noise conclusions and both Gaussian trial bounds apply with $q$ replacing $s$ in the positive-residual regime; constants and the original $T_0,s_0$ need not change.
\end{enumerate}
\end{theorem}
\begin{proof}
The cross-world constant difference is $\Delta r+b_1-b_0$, whose absolute value is at least $s-2E$ when positive. If $s\le2E$, take $r_1=s,r_0=0$ and $b_0=s/2,b_1=-s/2$, with identical modes. This gives identical functions for all times and identical Gaussian transcript laws even for adaptive policies. Reverse signs for negative drift.

For $s>2E$, take $r_1=s,r_0=0,b_0=E,b_1=-E$. The observed constant difference is exactly $q=s-2E$. Apply the interpolation construction with $u=-qB^{-1}e_0$ for any menu of at most $d$ tags, and the Lagrange construction with $u=qv$ for the full-window pair. Both stay legal because $q\le s$, and their observed differences have the required properties. The grid bound applies to any pair using the effective constant gap $q$, giving the two-sided bounds and exact grid sufficiency. Midpoint errors, Gaussian KL and grid mean tails now use $q$ in place of $s$ with the same proofs.
\end{proof}

\begin{remark}[Meaning of independent]
The two-world independent interval model does not say that a repeated observation changes the physical offset within a world; it is a single unknown constant for that record. Even if one physical offset is fixed but unmeasured, an ordinary composite null--alternative comparison can still compare different possible values. Cancellation requires known subtraction, a genuine paired contrast with shared offset, or an explicit same-offset restriction on the cross-world comparison. A time-varying offset is a different nuisance contract; if only bounded pointwise it can be included in a deterministic error bound instead. Calibration cannot be assumed to improve merely by taking more trials.
\end{remark}

\section{Variants, interpretation, and limitations}
\begin{center}
\small
\begin{tabular}{@{}p{.43\linewidth}p{.49\linewidth}@{}}
\toprule
Observation or nuisance contract & Proven conclusion \\
\midrule
Predetermined exact tags, short $T$, small $s$ & $\le4L$ tags fail for some legal pair; $4L+1$ on grid suffice.\\
Exact grid, arbitrary positive $T$ & Distinct constants cannot give equal samples.\\
Full short-window record & Worst-case absolute gap of order $sT^{4L}$.\\
Independent Gaussian scalar trials & Matched hard-budget order at fixed error, adaptive converse.\\
Independent DC residual radius $E$ & All-time alias if $s\le2E$; otherwise replace $s$ by $s-2E$.\\
\bottomrule
\end{tabular}
\end{center}
If $L=0$, no annihilator is needed. One exact tag suffices and $D_\infty=D_X=s$ for nonempty $X$ and admissible $s$; the bounded-error threshold is $s>2\varepsilon$. With Gaussian repeats at one tag the chain-rule lower and sample-mean upper give $\Theta(1+\sigma^2/s^2)$ for fixed error (and the same logarithmic dependence for $\delta\le1/4$). Independent DC offsets again give the gap $(s-2E)_+$.

The distinct poles used in the hard examples are chosen once, strictly interior, and are not an assumption about the poles of all records. Their $2L$ positive frequencies belong to two different physical worlds. The ability to shrink amplitudes is essential; the lower constructions need not survive a positive minimum amplitude, a known shared mode set, or calibrated frequencies and decay rates. The constants can become large or small as the fixed bands narrow or $L$ increases; the theorem does not take these limits jointly. The positivity of $g_-$ ensures that the constant discrete node cannot be aliased by any damped node, even over long time intervals. On short windows, attenuation and phase motion are not sufficient to avoid cancellation of $4L$ Taylor coordinates by two independently chosen mode sets. The failure is a uniform discrimination obstruction, not a numerical failure of a particular regression.

A single predetermined exact menu lower is not a lower bound on the noiseless adaptive tag count. Similarly no assertion is made about a mean-budget sequential test, an integrated observation operator, or an algorithm that actually estimates the unknown poles from a noisy record. The fixed-grid classifier simply separates feasible images. These distinctions delimit the model question and the role of the classical annihilator.

\section{Reproducibility and conclusion}
The accompanying public archive contains both original J300-A exact-arithmetic checkers. The earlier internal T162 study and the R01 and independent R02 audit records are retained in the research archive. The historical model and all results used from it are stated and derived here; no access to those records is required to verify the present claims. R01's checker exercises determinant and moment identities, clustered polynomial surrogate divided differences bounded by an analytic exponential remainder, and discrete annihilation. R02 independently exercises explicit Lagrange weights at continuous jet and discrete sample nodes, conjugate real coefficients, the two-world split, repeated-root annihilation, and projection/offset endpoints. The surrogate and rational discrete-node examples are algebraic diagnostics, not numerical solutions of arbitrary exponential interpolation or universal band or apparatus certificates. The analytic proofs above establish the uniform claims. The historical checks are preserved; the relevant entries were read but the historical full suite was not re-certified. No formal proof-assistant certificate is asserted.

Within the frozen scalar model a finite record has two distinct limitations. Even exact observations at at most $4L$ predetermined times cannot uniformly decide a small DC signal on a short window. The optimal $4L+1$ grid repairs exact identifiability but only at absolute resolution of order $sT^{4L}$, which produces the $T^{-8L}$ independent Gaussian trial factor. In contrast, an independently variable unknown constant calibration residual has an exact threshold below which arbitrarily many observations cannot help. These conclusions require neither separated-pole estimation nor a physical reconstruction of any experiment.

\paragraph{Data and code availability.}
No empirical data are used. The public reproducible bundle includes the manuscript source, original J300-A checkers, build instructions and SHA-256 manifest. The source provenance and closure record identify the precise authenticated bytes.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}